\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,hyperref}
\usepackage{graphicx}

\hypersetup{hidelinks,pdfauthor={Sultan Zhanakhmetov},pdftitle={Individual eigenvalues of model-space Gram matrices with varying Blaschke products}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}\newtheorem{remark}{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\,d}\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\LL}{\mathcal L}
\newcommand{\eps}{\varepsilon}\newcommand{\TT}{\mathbb T}
\newcommand{\ii}{\mathrm i}
\allowdisplaybreaks
\title{Individual eigenvalues of model-space Gram matrices with varying Blaschke products}
\author{Sultan Zhanakhmetov\\[-1pt]\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID 0009-0001-4191-7689}}
\date{30 December 2026}
\begin{document}\maketitle
\begin{abstract}
We study individual eigenvalues of weighted reproducing kernel matrices on a real midpoint grid in the disk. The zeros of the finite Blaschke products may repeat and vary with the matrix size in a compact subdisk. We assume weak convergence of their normalized Poisson measures and regularity of a constrained logarithmic equilibrium on an interval and a circle. For indices within bounded distance of a fixed interior fraction of the size, we obtain a relative asymptotic formula. Its exponential rate and phase use the current Poisson measure. The prefactor is $2\pi$ times a periodic function determined by a root of a theta series. We express its parameters by conductor energies and identify the period matrix of the full series using the Schottky double. The prefactor is constant on the full phase torus exactly when each plate has one free band. In a symmetric example we verify regularity and prove that adding a single zero reverses an alternating spectral statistic.
\end{abstract}

\section{The spectral question}
Suppose we know the exponential rate of the $k$th eigenvalue of a large Gram matrix. How much of the eigenvalue is still undetermined? For a weighted Cauchy matrix with one free interval, the midpoint rule leaves a factor of $2\pi$ \cite{C}. Here we ask what happens when the reproducing kernels are projected onto a finite-dimensional model space.

\paragraph{One band on each plate.}
The projection introduces a second grid. The original nodes lie on a real interval $X$ inside the disk. The new nodes lie on the unit circle $Y$ and are determined by the Blaschke product defining the space. Each term in the Clark expansion of a principal minor of order $k$ selects $k$ nodes from each grid. We call the unselected nodes \emph{holes}. In the limiting equilibrium their density can be positive on several intervals or arcs, which we call free bands.

Start with one free band on each plate. Write $q$ for the target fraction of the spectrum and $s=k-nq-1/2$ for the displacement from the midpoint convention. Under the regularity conditions below, for bounded $s$ we obtain
\[
  e^{nS_n+2a_n s}\lambda_k=2\pi+o(1).
\]
Here $S_n$ and $2a_n$ are the slope and curvature of the minimum energy as the selected mass varies. We use the current array of zeros to compute both quantities. Even a small change in the slope can matter once it is multiplied by $n$.

\paragraph{What changes when a band splits?}
With two free arcs on $Y$, the equilibrium specifies how to divide the holes between them. The optimal division usually assigns a fractional number to each arc. The matrix allows only integer counts. Moving one hole changes a mass by $1/n$, and the energy is stationary under this transfer. Its quadratic change survives multiplication by $n^2$ in the logarithm of the minor sum. This is the source of the phase dependence.

\clearpage
\noindent\textbf{An example with two limits.}
Take $n=10l$, $N=6l$ and $k=5l$. Half the zeros are at $1/2$ and half at $-1/2$. For the interval grid specified in \eqref{sym}, the two free arcs are exchanged by reflection. Each receives half of the $N-k=l$ holes in the continuous optimum.
\begin{figure}[!ht]
\centering\includegraphics[width=.91\linewidth]{plates.pdf}
\caption{Free bands in the symmetric example. Each fraction is the share of circle holes on that arc. The interval on the right shows the two short regions without holes near the endpoints.}\label{figbands}
\end{figure}

If $l$ is even the optimal split is available. If $l$ is odd the two nearest splits have equal cost. Passing from a minor sum to one eigenvalue involves neighboring orders, so both parities enter the answer. Section~\ref{example} shows that the two phases are $1/4$ and $3/4$. They give opposite logarithmic corrections.
\begin{figure}[!ht]
\centering\includegraphics[width=.95\linewidth]{branches.pdf}
\caption{The normalized eigenvalue $e^{nS-a}\lambda_{n/2}$ for \eqref{sym}. Points come from direct diagonalization. The dashed limits use the equilibrium alone, with $f_*=f(1/4)\simeq0.3333$. Here $s=-1/2$.}\label{figbranches}
\end{figure}

The two limits have geometric mean $2\pi$. For general arrays the phases need not alternate. We will separate the dependence on the full phase torus from the question of which phases a given sequence visits.
\clearpage
\subsection*{The matrix and the equilibrium}

Let $z$ be real analytic on a neighborhood of $[0,1]$, with $z'>0$ and $X=z([0,1])\Subset(-1,1)$. Put $Y=\TT$, $\gamma=z_\#dt$ on $X$ and
\[
 t_i=(i+1/2)/n,\quad x_i=z(t_i),\quad d_i=z'(t_i)/n,\qquad 0\le i<n.
\]
Let $B_n$ be a finite Blaschke product of degree $N=N_n$, with arbitrary phase and zeros $\alpha_{nl}$ counted with multiplicity, $|\alpha_{nl}|\le r_0<1$. Write
\begin{equation}\label{matrix}
 M_{ij}=\sqrt{d_i d_j}\,
 \frac{1-B_n(x_i)\overline{B_n(x_j)}}{1-x_ix_j},
 \qquad \lambda_1\ge\cdots\ge\lambda_{\min(n,N)}>0
\end{equation}
for the Gram matrix of weighted kernels in $H^2\ominus B_nH^2$ and its positive eigenvalues. The rank follows in Section~\ref{clark}. Assume
\[
 d\beta_n=b_n(\theta)\dd\theta,\qquad
 b_n(\theta)=\frac1{2\pi n}\sum_{l=1}^N
 \frac{1-|\alpha_{nl}|^2}{|e^{\ii\theta}-\alpha_{nl}|^2},
 \qquad \beta_n\Rightarrow\beta,\qquad \nu_n=N/n\to\nu>0.
\]
Here $\nu$ is finite. We impose no spacing condition and no convergence rate.

\paragraph{Two plates.}
Use the kernel $-\log|x-y|$, the potential $U^\mu$ and the energy $I(\mu)=\int U^\mu\dd\mu$. At $0<Q<\min(1,\nu_n)$ minimize
\begin{equation}\label{energy}
 I(\sigma_X-\sigma_Y),\qquad
 0\le\sigma_X\le\gamma,\quad 0\le\sigma_Y\le\beta_n,\quad
 |\sigma_X|=|\sigma_Y|=Q .
\end{equation}
Existence follows by compactness and lower semicontinuity, since the plates are separated. Strict convexity follows from positive energy on nonzero neutral differences. Indeed for a smooth neutral charge $\chi$, integration by parts gives $2\pi I(\chi)=\int_{\mathbb C}|\nabla U^\chi|^2$. Smoothing and passage to the limit give this identity for the finite-energy charges used below. For densities in $L^s$, $s>1$, this follows directly by local integrability of every finite power of the logarithm and H\"older's inequality.

The holes are $\zeta_X=\gamma-\sigma_X$ and $\zeta_Y=\beta_n-\sigma_Y$. Divide each plate into cells using fixed cuts in gaps, assigning boundary points to one cell. Write $\eps_a=1$ on $X$, $\eps_a=-1$ on $Y$ and $\rho_\zeta=\sum_a\eps_a\zeta_a$. The cost in \eqref{energy} equals $I(\gamma-\beta_n)-\LL_n(\zeta)$, where
\begin{equation}\label{holes}
 V_{n,a}=2\eps_a U^{\gamma-\beta_n},\qquad
 \LL_n(\zeta)=\sum_a\int V_{n,a}\dd\zeta_a-I(\rho_\zeta).
\end{equation}

\paragraph{Regularity (R).}
Fix $0<q<\min(1,\nu)$. In the limiting problem with $\beta$ at $Q=q$, assume the following.
\begin{enumerate}
\item The holes occupy $r_X,r_Y\ge1$ disjoint closed intervals or arcs respectively, one in the interior of each cell. Cut the circle in a gap.
\item In arclength on each band $[A,B]$ their density is
$\sqrt{(x-A)(B-x)}$ times a strictly positive analytic function up to both ends. The ratios to the corresponding upper densities are uniformly below one.
\item $V_a-2\eps_a U^{\rho_\zeta}$ is constant on the bands of each plate and strictly smaller everywhere else on that plate, including the endpoints of $X$.
\end{enumerate}
Here and below omission of $n$ on the field denotes the limiting problem. Condition (R) concerns this one problem only.

\paragraph{Parameters.}
Set $r=r_X+r_Y$, $g=r-2$. Keep all cell masses except the last on each plate as independent coordinates $h\in\R^g$. Recover the full vector $\tau$ using totals $1-Q,\nu_n-Q$. Write $F_n(Q,h)$ for the minimum in \eqref{energy} with these hole masses and put
\[
 h_n(Q)=\arg\min_h F_n(Q,h),\quad F_n(Q)=F_n(Q,h_n(Q)),\quad
 S_n=F_n'(q),\quad a_n=F_n''(q)/2,
\]
\[
 p_n=h_n'(q),\qquad C_n=\tfrac12\partial_h^2 F_n(q,h_n(q)).
\]
Their limiting counterparts use $\beta$. Section~\ref{stable} proves that these definitions are regular and $a>0$, $C>0$. Define
\begin{equation}\label{series}
 \theta_C(v)=\sum_{l\in\Z^g}e^{-(l-v)^TC(l-v)},\quad
 T_u(w)=\sum_{i\in\Z}(-w)^i e^{-a(i+1/2)^2}
 \theta_C(u+p(i+1/2)).
\end{equation}
For $g=0$ set $\theta_C=1$. The index on a circle means the winding number of its image about zero, taken counterclockwise.

\begin{theorem}\label{main}
Under (R), for every $u\in\R^g/\Z^g$ there is a unique positive root $w(u)$ of $T_u$ across whose modulus the index changes from $-1$ to $0$. It is simple. The function $f(u)=-\log w(u)$ is continuous and odd. Uniformly for integers $k$ with $s=k-nq-1/2$ bounded,
\begin{equation}\label{sharp}
 \boxed{\displaystyle \lambda_k=2\pi\exp\{-nS_n-2a_n s+
 f(nh_n(q)+p_n s)\}(1+o(1)).}
\end{equation}
The function $f$ vanishes identically precisely when $p\in\Z^g$, including $g=0$. The geometric mean of $2\pi e^f$ over the torus is $2\pi$.
\end{theorem}

\begin{corollary}\label{geometric}
Under \textup{(R)}, $f\equiv0$ on the phase torus if and only if $r_X=r_Y=1$. If $g>0$, every independent filling derivative satisfies $-1<p_i<0$.
\end{corollary}

The actual sequence oscillates after removal of the smooth exponential precisely when $f$ takes different values on the phase accumulation set. A phase average need not describe a given orbit. Section~\ref{example} proves that two distinct values occur even for exactly symmetric data.
\begin{table}[htbp]
\centering\small
\caption{Notation for the equilibrium and the spectral formula.}\label{notation}
\begin{tabular}{@{}ll@{}}\toprule
Symbol & Meaning\\\midrule
$n,N,k$ & Grid size, Blaschke degree and eigenvalue index\\
$\gamma,\beta_n$ & Available mass on $X$ and $Y$ respectively\\
$\sigma_X,\sigma_Y$ & Selected measures of common mass $Q$\\
$\zeta_X,\zeta_Y$ & Hole measures of masses $1-Q$ and $\nu_n-Q$\\
$r_X,r_Y,g$ & Band counts and number $r_X+r_Y-2$ of free fillings\\
$\tau,h,h_n(Q)$ & All hole masses, independent masses and their optimum\\
$F_n(Q,h),F_n(Q)$ & Energy at prescribed and optimal fillings\\
$S_n,2a_n$ & First and second derivatives of $F_n(Q)$ at $q$\\
$p_n,2C_n$ & Filling derivative and Hessian in the filling variables\\
$s,u$ & Index displacement and phase modulo $\Z^g$\\
$T_u,w(u),f(u)$ & Laurent series, selected root and $-\log w(u)$\\\bottomrule
\end{tabular}
\end{table}

\paragraph{Relation to earlier work.}
Clark's basis \cite{Clark} gives a Cauchy factor of \eqref{matrix}. Displacement bounds \cite{BT} control its singular value ratios. The multi-cut expansions of Borot and Guionnet \cite{BG} and Borot, Guionnet and Kozlowski \cite{BGK} describe partition functions with constrained fillings. Our task is to retain the normalization through two discrete quadratures and locate one ordered eigenvalue after summing fillings. The example in \cite{prior} motivates the two-plate formulation. Under $x=(1+w)/(1-w)$ the half-plane product $\Theta$ becomes $B(w)=\Theta(x)$, with zeros $(\mu-1)/(\mu+1)$. The Jacobian identity
$\sqrt{x'(w)x'(v)}/(x(w)+x(v))=1/(1-wv)$ for real $w,v$ preserves midpoint weights in the kernel.

Bertola, Katsevich and Tovbis \cite{BKT} studied a finite Hilbert transform on several intervals. Their Theorem 6.1 and Corollary 6.3 pair each sufficiently large approximate logarithmic level, determined by a line meeting a theta divisor, with a unique exact level at distance $O(\kappa^{-1/2})$. The counting estimate in their Proposition 7.11 leads to an $O(1)$ remainder in the logarithmic law indexed by rank in Theorem 7.13. We distinguish this local matching from the assignment of the ordered index. Here both grids vary and $k=nq+O(1)$. Our assignment uses a change of winding number, giving a relative formula for that particular index. We do not address the indexing problem for the continuous transform.

The Cauchy two-matrix model of Bertola, Gekhtman and Szmigielski \cite{BGS} provides another example of an attractive cross interaction. Borot, Gorin and Guionnet \cite{BGG} give fixed-filling expansions for several groups of discrete particles. We compare their pair weights with ours after Theorem~\ref{sector}. Our proof uses the continuous expansion of \cite{BGK} after relative quadrature.

\paragraph{Scope within the series.}
For $B_n(w)=w^N$ write $x_i=e^{-\delta \varphi(1-t_i)}$ with increasing positive rates $\varphi$ and $\delta>0$. Then $d_i=\delta x_i\varphi'(1-t_i)/n$ and
\[
 M_{ij}=\frac{\delta\sqrt{\varphi'(1-t_i)\varphi'(1-t_j)}}{n}
 \sum_{m=0}^{N-1}(x_ix_j)^{m+1/2}.
\]
This is exactly the half-step matrix of \cite{sample} in reversed order. Wherever (R) holds with one band per plate, \eqref{sharp} gives its regular $2\pi$ law in the current-field parametrization. The identity alone does not verify (R) or supply the other sampling offsets and the transition window in \cite{sample}. The full Hardy kernel of \cite{C} corresponds to the zero function, and the continuous finite-time Laplace problems \cite{lap,lapsharp} use singular inner functions. These lie outside our finite-product hypotheses.

\paragraph{Proof plan.}
We first differentiate the equilibrium and identify its capacitance matrix. We then take complements on both grids, replace the sums by integrals and compare the latter with independent Gaussian ensembles. A comparison with fixed interactions permits varying arrays. Finally a spectral gap selects the root in \eqref{series}. No conclusion at a loss of regularity is assumed.

\section{Moving fields and capacitance}\label{stable}
Two features of the equilibrium enter the spectral formula. Its first derivatives set the exponential scale, while its second derivatives measure the cost of transferring charge. We first show that the bands persist when the zeros move. This lets us compute those costs on the original bands, even though their endpoints vary.

The Poisson densities converge analytically on a common neighborhood of the circle. To see this, factor the denominator into $(1-\alpha e^{-\ii\theta})(1-\bar\alpha e^{\ii\theta})$. On smaller strips inside $|\im\theta|<-\log r_0$ we have a normal family, and weak convergence identifies every limit. Also $2\pi b_n\ge\nu_n(1-r_0)/(1+r_0)$. The potential of the Poisson probability $P_\alpha$ on the closed disk is $-\log|1-\bar\alpha w|$, by harmonic extension and integrability at the boundary. Thus $V_n$ converges uniformly on both plates and analytically near the bands. For the contribution of $\gamma$ on $X$, separate the divided difference of $z$ from $\log|t-s|$ and integrate the latter explicitly.

\begin{lemma}\label{local}
For all nearby fields and cell masses the maximizer in \eqref{holes} at fixed masses has the same band structure, analytic dependence of the endpoints and analytic density factors. The value has bounded derivatives through order three in the masses locally uniformly. The reduced equilibrium has the same properties near $q$.
\end{lemma}
\begin{proof}
We treat the field from the other bands as given when solving on a single band. The key step is to show that coupling these solutions back together gives an invertible linearization.

Choose slightly enlarged disjoint intervals around the bands with unit speed charts $\psi_a$. The kernels
\[
 L_{ab}(x,t)=\eps_a\eps_b\log|\psi_a(x)-\psi_b(t)|
 -{\bf1}_{a=b}\log|x-t|
\]
are real analytic, with $L_{aa}(x,x)=0$. Use local coordinates for fields and measures. The effective scalar fields solve
\begin{equation}\label{implicit}
 W_a=-V_a-2\sum_b L_{ab}\mu_b(W_b,\tau_b).
\end{equation}
Here the scalar functional maximized is $\iint\log|x-t|\dd\mu(x)\dd\mu(t)-\int W\dd\mu$ at mass $\tau$. With $\omega_{AB}$ the arcsine probability on $[A,B]$, the endpoint equations and density are
\[
 \int W'\dd\omega_{AB}=0,\qquad \int tW'(t)\dd\omega_{AB}=2\tau,\qquad
 \frac{d\mu}{dx}=\frac{\sqrt{(x-A)(B-x)}}{2\pi}H(x),
\]
\[
 H(x)=\int\frac{W'(x)-W'(t)}{x-t}\dd\omega_{AB}(t).
\]
Indeed the Cauchy transform is
$\frac12\sqrt{(w-A)(w-B)}\int W'(t)/(w-t)\dd\omega_{AB}(t)$
with square root asymptotic to $w$. Its two boundary values sum to $W'$ and the normalization at infinity gives the two equations. Conversely division by the square root recovers this formula by the jump relation, since endpoint singularities are at most inverse square roots. The columns of the endpoint Jacobian are $H(A)(1,A)^T/2$ and $H(B)(1,B)^T/2$. This follows by integrating by parts in the arcsine parameter, using
$\partial_A\int f\dd\omega_{AB}=\frac12\int(f(t)-f(A))/(t-A)\dd\omega_{AB}$. Thus the Jacobian is invertible.

Use the sup norm on functions continuous on closed complex neighborhoods of the local intervals, holomorphic inside and real on the real axis. Take derivatives on smaller neighborhoods of the bands. After affine substitution in the integrals the scalar solution acts analytically on analytic tests. The derivative in $W$ of \eqref{implicit} with all terms on the left is identity plus compact, since $L$ extends in its output variable to a larger neighborhood.

A null vector yields variations $\chi_a=\dot\mu_a$ of mass zero on every component. Differentiating the moving square roots produces integrable inverse square roots and no boundary atoms. Differentiation of the level equation on interior subintervals shows that the potential of $\sum_a\eps_a\psi_{a\#}\chi_a$ is constant on each band. For this differentiation split off a fixed neighborhood of the evaluation point away from the moving ends. Continuity extends the constants to the ends. Pairing with the variation gives zero energy, so the variation and then $\dot W$ vanish. The Fredholm alternative and analytic implicit function theorem apply.

The strict slack persists by continuity. Near an endpoint the derivative of the scalar cost $2U^\mu+W$ outside the band is the signed square root of $|(x-A)(x-B)|$ times $H(x)$, positive on the right and negative on the left. Away from these neighborhoods compactness preserves the strict gaps. These inequalities and strict convexity prove global optimality under the prescribed masses. The argument also applies to the unrestricted local density problem with those masses on the enlarged intervals. The value is analytic by affine substitution, separating the integrable logarithm. The reduction in the last assertion follows from the positive Hessian proved next, applied first at fixed cell masses.
\end{proof}

\begin{proposition}\label{capacity}
Let $v=(v_Q,v_h)$ prescribe a change $\dot\tau$ via the two mass constraints. At any of the above equilibria,
\begin{equation}\label{cap}
 \tfrac12 v^T\nabla^2 F_n(Q,h)v
 =\min\{I(\chi):\ \supp\chi\subset\textstyle\bigcup_a E_a,\
 \chi(E_a)=\eps_a\dot\tau_a\},
\end{equation}
where $E_a$ are the current closed bands and the competitors are signed finite-energy charges. At the optimal filling this equals
$a_n v_Q^2+(v_h-p_n v_Q)^TC_n(v_h-p_n v_Q)$ at $Q=q$.
\end{proposition}
\begin{proof}
Consider an infinitesimal redistribution of the band masses. The resulting potential solves a conductor problem, which lets us identify the quadratic cost by orthogonality.

The derivative of the signed hole measure is supported on the original bands and has the displayed masses. The differentiated level equations make its potential constant on each band. Its pairing with any difference of competitors therefore vanishes. Neutrality and positivity prove minimality. For the factor two, the first derivative of the cost is the sum of its first-variation levels times $\dot\tau_a$. Differentiating each level at a fixed interior point gives $2\eps_a U^{\dot\rho}$ there, where $\dot\rho$ denotes that derivative of signed holes. This proves \eqref{cap}. The form is strictly positive for $v\ne0$ since the mass map is injective. Thus $\partial_h F_n=0$ gives the analytic minimizing branch by implicit differentiation, with equal levels on each plate. Completing the square gives the assertion.
\end{proof}
In the normalization of \eqref{cap}, the matrix of the form is the inverse capacitance form on the indicated space of charges. The reduced curvature permits charge redistribution within each plate.

\begin{proof}[Proof of Corollary~\ref{geometric} assuming Theorem~\ref{main}]
Allow charge to redistribute freely within each plate. To rule out an integer filling derivative, it suffices to show that each band carries a strict share of the total charge on its plate.

Work at the limiting equilibrium. Differentiate the signed hole charge along the optimizing branch $Q\mapsto h(Q)$ at $q$, and denote the derivative by $\chi$. Its masses on the unions of bands on $X$ and $Y$ are $-1$ and $+1$, respectively. The levels remain equal within each plate for nearby $Q$. Differentiating at interior points as in Proposition~\ref{capacity} gives one constant potential $L_X$ on all interval bands and another $L_Y$ on all circle bands. Thus $L_Y-L_X=I(\chi)>0$.

The complement of these disjoint proper arcs and segments in the sphere is connected. The potential is continuous by the inverse square-root bounds and harmonic off the bands, including at infinity by neutrality. It lies strictly between the two levels there by the strong maximum principle. At an interior point of a slit let $\partial_+$ and $\partial_-$ denote the two normal derivatives directed from the slit into the domain. Subtracting the constant boundary value and reflecting locally gives regularity on either bank. Hopf's boundary lemma gives two positive derivatives on $X$ and two negative ones on $Y$. Since $-\Delta U^\chi=2\pi\chi$, the density is
\[
 -(\partial_+U^\chi+\partial_-U^\chi)/(2\pi).
\]
There are no endpoint atoms. Every unsigned hole mass therefore has strictly negative derivative, and these derivatives sum to $-1$ on each plate. On a plate with several bands each derivative lies strictly between $-1$ and $0$. On a plate with one band there is no independent coordinate. The criterion in Theorem~\ref{main} proves the claim.
\end{proof}
In particular $-p_i$ is the fraction of a unit increment of particle mass assigned to band $i$ on its plate. A constant phase subsequence can still have a constant prefactor even when $g>0$.

\subsection*{The full theta series and the Schottky double}
For clarity we give the normalization. At the limiting optimum put
\[
 \mathsf P=\tfrac12\nabla^2 F(q,h(q))=
 \begin{pmatrix}a+p^TCp&-p^TC\\-Cp&C\end{pmatrix}.
\]
Writing $w=e^x$ and $v_{i,l}=(i+1/2,l-u)^T$ in block notation gives
\[
 e^{x/2}T_u(e^x)=
 \sum_{i\in\Z,\,l\in\Z^g}(-1)^i
 \exp\{-v_{i,l}^T\mathsf P v_{i,l}-x(i+1/2)\}.
\]
Thus in the convention $\exp(\pi\ii m^T\Omega m+2\pi\ii m^Tz)$ the full series has period matrix $\ii\mathsf P/\pi$ and, up to a nonzero factor, is a theta function along an affine line. The filling block $C$ alone has one fewer dimension.

Here is the geometric identification, following the harmonic-measure construction of \cite[Sec.~3, Eq.~(3.5)]{KMZ}. Open the slits of the complement on the sphere, retaining both banks. This gives a bordered surface of genus zero with $r$ boundary circles. Near a tip the square root of a local coordinate straightening the slit gives a regular boundary chart. Its double has genus $r-1=g+1$. Ground the last $Y$ component. For the other components let $\omega_j$ be the harmonic measures and define the reduced matrix
\[
 \mathsf D_{ij}=\frac{1}{2\pi}\int\nabla\omega_i\cdot\nabla\omega_j\,dA .
\]
This is positive definite by the boundary values. Green's identity and the jump formula above show that a vector of potentials relative to ground produces charges $\mathsf D$ times that vector on the ungrounded components. The integral is conformally invariant and the regular tip charts justify Green's identity there.

Take doubled paths from ground to the other components as $a$-cycles, returning on the back, and the corresponding boundary circles as $b$-cycles, oriented with the domain on the left. The differentials $\partial\omega_j$ on the front extend by negative conjugation on the back. Their $a$-periods are the boundary value differences, hence the identity. Their $b$-periods are $\ii/2$ times the integrated outward normal derivatives, hence $\ii\pi\mathsf D$. Exchanging cycles by $(a,b)\mapsto(b,-a)$ gives $\ii\mathsf D^{-1}/\pi$.
Finally let $\mathsf J$ send $(v_Q,v_h)$ to the ungrounded signed charge increments in \eqref{cap}. This map is integral unimodular. Indeed the independent entries are recovered up to their plate signs, and $v_Q$ is minus the sum on $X$. Writing cycles as columns, apply $\mathsf J^{-1}$ to the exchanged $a$-cycles and $\mathsf J^T$ to the exchanged $b$-cycles. Renormalizing the differentials gives
\[
 \Omega=\frac{\ii}{\pi}\mathsf J^T\mathsf D^{-1}\mathsf J
 =\frac{\ii}{\pi}\mathsf P
\]
by Proposition~\ref{capacity}. The identification concerns the full series and depends on the cycle convention.

\section{Clark nodes and the complementary sums}\label{clark}
Our starting point is the sum of the principal minors of a given order. A Clark basis turns each term into a sum over choices of nodes on the circle. Taking complements on both grids leaves the holes as the variables of summation. The holes concentrate in bands separated from the ends of the cells.

Let $\mathcal X=\{x_i\}$, $\mathcal Y=\{u\in Y:B_n(u)=\ii\}$ and $v_n(u)=|B_n'(u)|=2\pi n b_n(\arg u)$. The increasing argument gives exactly $N$ simple nodes. The boundary kernels there are orthogonal with squared norms $v_n(u)$, by evaluation of the kernel and its diagonal limit. Telescoping the product gives rank at most $N$, so these normalized kernels form a basis. Thus $M=AA^*$ with
\[
 A_{iu}=\frac{\sqrt{d_i}(1+\ii B_n(x_i))}{\sqrt{v_n(u)}(1-x_i\bar u)}.
\]
All square minors of admissible sizes are nonzero by the Cauchy formula. For arbitrary finite sets on the two plates write
\[
 D(I,J)=\frac{|\Delta(I)\Delta(J)|^2}{\prod_{x\in I,u\in J}|x-u|^2},
\]
where $\Delta$ is the Vandermonde product. The coefficient $e_j$ of $t^j$ in $\det(1+tM)$ sums, by Cauchy--Binet, the weights
$D(I,J)\prod_{x_i\in I}d_i|B_n(x_i)-\ii|^2\prod_{u\in J}v_n(u)^{-1}$
over $|I|=|J|=j$.

Write $B_n=P_0/Q_0$ with $Q_0(w)=\prod_l(1-\bar\alpha_{nl}w)$, $P_X(w)=\prod_i(w-x_i)$, and $c_0$ the modulus of the leading coefficient of $P_0-\ii Q_0$. Let $K_n$ be the weight just displayed evaluated on the two full grids, even of unequal sizes, times $c_0^{2(N-n)}$. For $H_X=\mathcal X\setminus I$, $H_Y=\mathcal Y\setminus J$ the same summand equals
\begin{equation}\label{comp}
 K_n D(H_X,H_Y)
 \prod_{x_i\in H_X}\frac{|Q_0(x_i)|^2}{d_i|P_X'(x_i)|^2}
 \prod_{u\in H_Y}\frac{|P_X(u)/Q_0(u)|^2}{v_n(u)} .
\end{equation}
Indeed deleting each point divides by its same-grid squared distances and restores its cross distances. Pair corrections for two deletions give $D(H_X,H_Y)$. The monic node polynomial on $Y$ has derivative of modulus $v_n|Q_0|/c_0$ at its roots. The remaining power of $c_0$ is $2(|H_Y|-|H_X|)=2(N-n)$.

Let $Z_{j,l}$ sum \eqref{comp} at cell counts $m_a=n\tau_a$, with totals $m_X=n-j$, $m_Y=N-j$ and independent counts $l=nh$. In the following statement $Q=j/n$.
\begin{theorem}\label{sector}
In a sufficiently small closed neighborhood of the limiting equilibrium masses, uniformly over integral counts there,
\[
 Z_{j,l}=K_n(2\pi)^{-m_X} n^{-r/12}
 \exp\{n^2[I(\gamma-\beta_n)-F_n(Q,h)]+\mathcal D(\tau,\beta_n)\}
 (1+o(1)),
\]
where $\mathcal D$ is continuous in the regular parameter chart. The estimate is uniform on compact subsets of that chart with common analytic neighborhoods and the grid bounds above.
\end{theorem}

\begin{remark}[Comparison with discrete ensembles]
The main obstacle to applying \cite{BGG} directly is the geometry of the pair distances. Straightening even a uniform angular grid on an arc adds
\[
 \log\left|\frac{\sin((x-y)/2)}{(x-y)/2}\right|
\]
to the logarithm of the distance. Its mixed derivative is nonzero, so one-point weights cannot absorb it. The local analytic fields are compatible with the regular part of the weight in \cite[Assumption 4]{BGG}. Also, the sign matrix $(\eps_a\eps_b)_{ab}$ is positive semidefinite with unit diagonal, consistent with \cite[Assumption 1]{BGG}.

There is a smaller discrepancy even on straight uniform grids. For a positive lattice difference $d>1$ between separated groups, the factor in \cite[Eq.~(2.8)]{BGG} at interaction $-1$, omitting the scale power, is
\[
 \frac{\Gamma(d+1)\Gamma(d-1)}{\Gamma(d)\Gamma(d+2)}
 =\frac{1}{d^2-1}.
\]
The corresponding factor in \eqref{comp} is $d^{-2}$. The log difference is $O(n^{-2})$ per macroscopically separated pair and can contribute at order one in a sector. As far as we can see, the smooth pair terms above are not covered by the hypotheses of \cite[Theorems 9.1 and 9.3]{BGG}. Recovering our linear normalization would also require evaluating the smooth remainder multiplying the size in their Eq.~(9.24).
\end{remark}

\section{Relative quadrature on both plates}\label{quad}
A logarithmic estimate of a sector sum would lose the factor we seek. We therefore replace the sums by integrals one coordinate at a time and control the relative error throughout the replacement. Two facts make this possible. The remaining coordinates stay close to equilibrium, and the hole density stays strictly below the grid density.

For local intervals slightly wider than the bands, let $\mathcal I(m;W)$ denote the integral of $D(H_X,H_Y)\exp(\sum_a\sum_{x\in H_a}W_a(x))$ in arclength with $m_a$ labeled coordinates on each interval, divided by $\prod_a m_a!$. We allow the intervals to vary continuously on a small chart, keeping fixed inner and outer margins. We prove
\begin{equation}\label{replace}
 \frac{Z_{j,l}}{K_n(2\pi)^{-2m_X-m_Y}\mathcal I(m;nV_n+J/n)}
 =1+O(n^{-2})+O(e^{-c_1 n}).
\end{equation}

\paragraph{One-point weights.}
The Poisson identity gives $\log|Q_0(w)|=-nU^{\beta_n}(w)$ on both plates exactly. Write $G(t,s)=\log((z(t)-z(s))/(t-s))$ with continuous diagonal, and $[f]_0^1=f(1)-f(0)$ in $s$. Set
\[
 J_X(z(t))=\frac{t^{-1}+(1-t)^{-1}+[\partial_sG(t,s)]_0^1}{12},
 \qquad
 J_Y(u)=-\frac{[\partial_s\log|u-z(s)|]_0^1}{12}.
\]
The two weights in \eqref{comp} on the local intervals are respectively
\[
 (2\pi)^{-2}d_i e^{nV_{n,X}+J_X/n+O(n^{-3})},\qquad
 (2\pi)^{-1}\frac{2\pi}{v_n(u)} e^{nV_{n,Y}+J_Y/n+O(n^{-3})}.
\]
Indeed the singular product in $|P_X'(x_i)|$ is
$\Gamma(nt_i+1/2)\Gamma(n(1-t_i)+1/2)n^{1-n}$.
Stirling's formula gives the two corrections $-1/(24nt_i)$ and $-1/(24n(1-t_i))$. The smooth sum contributes $-[\partial_s G]_0^1/(24n)$ and omits $\log z'(t_i)$. On $Y$ only the smooth midpoint correction occurs. Globally the logarithms differ from $nV_n$ by $O(\log n)$, using the bounded Stirling remainder down to $nt_i=1/2$. Locally dropping the displayed remainders costs a relative $O(n^{-2})$ in a positive sum.

\paragraph{Grid coordinates.}
Use $w=z^{-1}(x)$ on $X$ and on each circle cell lift
\[
 w=(\arg B_n(e^{\ii\theta})-\pi/2)/(2\pi n),\qquad dw/d\theta=b_n(\theta).
\]
The nodes have $nw\in\Z+\alpha$ with $\alpha=1/2,0$ respectively. On $Y$ the length element per node is exactly $2\pi/v_n$. The derivative of the lift has real part bounded below on a fixed narrow complex strip. Integration along segments gives a uniform lower Lipschitz bound on local rectangles. Slightly enlarging them first gives a common inverse neighborhood and uniform derivative bounds. In these coordinates the equilibrium densities are bounded above by $1-\delta$ for some common $\delta>0$.

\paragraph{Concentration.}
The intermediate measures contain both discrete and continuous coordinates. We need one concentration estimate valid regardless of which labels have already been integrated.

Give each coordinate a label and use its cell empirical measure divided by $n$. Consider the original discrete sector, and also any local product in which an arbitrary subset of labels has been replaced by integrals with the indicated Jacobians. For each fixed weak neighborhood of the matching optimizer the probability of its complement is $O(e^{-c_2 n^2})$ uniformly. Here are the details.

Truncate each same-cell logarithm from below at $\log b$ for $b>0$ small. Removing the artificial diagonals costs $O(n|\log b|)$. All other pair terms on local intervals are smooth. In full cells truncate also same-plate pairs across cuts. Compactness followed by $b\downarrow0$ gives the upper bound by the supremum of \eqref{holes} over possible limits. The volume, factorial and point costs outside the field contribute at most $O(n\log n)$ to the logarithm. Full discrete limits obey the upper constraints by distinctness and the grid coordinates. Local mixed limits need not obey them. Lemma~\ref{local} gives the same unique optimum even without the upper constraints on the local intervals. Thus there is a uniform loss away from the optimizer, by subsequence compactness.

For the lower bound use midpoint quantiles of the optimizer in each cell. Consecutive ones are at least $1/(n(1-\delta))$ apart in $w$. Round discrete labels to nearest grid points and allow continuous labels intervals of radius $\epsilon/n$ with $\epsilon$ small. Distances for labels $j$ steps apart stay at least $c_3j/n$. The loss in restoring truncated logarithms is $O(n^2 b+n\log n)$ by summing $\log(Cnb/j)$ for $j\le Cnb$. The boxes have log volume bounded below by $-O(n\log n)$. Sending $b$ to zero proves the claim, also for cells with endpoints shifted by $O(1/n)$.

\paragraph{One coordinate.}
Concentration controls a whole empirical measure. We next isolate one coordinate, since a single point outside a band changes that measure by only $1/n$.

Fix the other coordinates close to equilibrium in the weak topology. Let $\ell_a$ be the first-variation level of \eqref{holes} for its cell. The conditional normalizer, with smooth Jacobians included and common constants removed, is at least $e^{n(\ell_a-\epsilon)}$ for any fixed $\epsilon>0$ after shrinking the neighborhood and taking $n$ large. To see this, take a closed interval inside the band in $w$. For a fixed truncation at distance $b$ in this coordinate, the truncated potential is uniformly close to its equilibrium counterpart by equicontinuity. The latter bounds the level from above in the sense that it is at least $\ell_a$ there.

For a discrete label discard candidates within $1/(3n)$ of another coordinate in the same cell. At most one is lost per neighbor and the number of neighbors in a slightly enlarged interval is at most $(1-\delta/2)n$ times the original length by slack and weak proximity. Hence at least $c_4n$ candidates remain. For each fixed neighbor the sum of truncation losses over these candidates is $O(nb+\log n)$ by grid spacing. The average total loss divided by $n$ is $O(b+n^{-1}\log n)$. In the continuous case integration of $\log(b/|w|)$ over $|w|<b$ gives $2b$ per neighbor. Jensen's inequality now gives the claimed lower bound. Smooth divided differences have uniformly bounded derivatives throughout this argument.

Outside the local interval the strict gap and the truncated upper bound give an exponentially smaller contribution. The error of truncating the equilibrium potential is $O(b)$ by bounded density. The same proof permits moving local ends slightly in their gaps. Missing one empirical atom changes bounded tests by $O(1/n)$, so bad configurations of the other labels have exponentially small probability at speed $n^2$ under the full law. A union bound over labels proves relative localization, including for the original weights by their global logarithmic bounds.

\paragraph{Contour estimate.}
Align local endpoints halfway between consecutive nodes. Continue the conditional integrand in $w$ using squared distances on $X$ and $4\sin^2((\theta-\theta')/2)$ on $Y$. Cross distances have analytic nonvanishing squared continuations on a common strip. After factoring the same-cell zeros as $(w-w_j)^2$, smooth real logarithms change in real part by $O(\mathfrak h^2)$ per term on $|\im w|=\mathfrak h$. For fixed small $\mathfrak h$ the remaining horizontal logarithms are continuous tests. The increase of the normalized equilibrium potential is at most
\[
 (1-\delta)\int_{\R}\log(1+\mathfrak h^2/t^2)\dd t+C \mathfrak h^2
 =2\pi \mathfrak h(1-\delta)+C \mathfrak h^2 .
\]
On vertical sides first truncate at a fixed $b$ using
$\log|t+\ii y|\le\log\max(|t|,b)+\mathfrak h^2/(2b^2)$.
Choose $b$ to preserve the endpoint gap, then $\mathfrak h$ to preserve that gap and make $C\mathfrak h^2<\pi\delta \mathfrak h$. Finally choose weak neighborhoods and the lower-bound tolerance small compared with both margins.

Integrate against $\pi\cot\pi(nw-\alpha)$ on the rectangle with the factor $1/(2\pi\ii)$. The residues give weights $1/n$. Subtract $-\ii\pi$ above and $\ii\pi$ below. The constants give the real integral by deformation of the two half contours. The remainders are $O(e^{-2\pi n\mathfrak h})$ on horizontal sides and bounded on the aligned vertical sides. The preceding estimates therefore give relative error $O(e^{-c_5n})$ on good configurations. For consecutive normalizers $U,W$ the bad contribution is bounded by $O(e^{-c_2n^2})(U+W)$ using concentration under each law separately. Absorption and telescoping over $O(n)$ labels, followed by restoration of the endpoints, prove \eqref{replace}.

\section{The continuous normalization}\label{bgk}
We now compute the size of the continuous integral, including the term linear in the particle count. Transporting each band to a semicircle isolates a Gaussian integral with explicit normalization. The remaining interaction depends on the array and can converge arbitrarily slowly. We bound its contribution by comparing finitely many fixed models at each base point. Appendix~\ref{appbgk} verifies the hypotheses of \cite{BGK} for those models.

\subsection{Transport to semicircles}
Write $\mu_a$ for the equilibrium holes in arclength, and $\omega$ for the probability with density $\sqrt{4-y^2}/(2\pi)$ on $[-2,2]$. The increasing transport $\phi_a$ from $\omega$ to $\mu_a/\tau_a$ extends analytically with positive derivative to ${\mathcal B}=[-2-\eta,2+\eta]$ for a common $\eta>0$. At either end the integrated density is distance to the power $3/2$ times a positive analytic factor. Raising to the power $2/3$ before inversion proves the assertion uniformly. We use the images of ${\mathcal B}$ as local intervals. Put $u_a=\psi_a\circ\phi_a$ and define
\[
 R_{ab}(y,t)=\eps_a\eps_b\log|u_a(y)-u_b(t)|
 -{\bf1}_{a=b}\log|y-t|,\qquad
 A_a(y)=V_{n,a}(u_a(y))+\tau_a y^2/2.
\]
The analytic diagonal $R_{aa}(y,y)=\log\phi'_a(y)$ supplies the Jacobian. Let $\mathcal N$ be the vector of counting measures, $\mu^0=(\tau_a\omega)_a$, $\Xi=\mathcal N-n\mu^0$. For kernels use brackets for bilinear integration, including all ordered pairs. Relative to the product of Gaussian weights
$\Delta(y_a)^2\exp(-m_a\sum_i y_{ai}^2/2)$,
the log density difference is exactly $R[\mathcal N,\mathcal N]+n A[\mathcal N]$.
The equilibrium equations imply that $2R\mu^0+A$ is constant on each semicircle support and hence on ${\mathcal B}$ by analyticity. Each $\Xi_a$ has zero mass. Centering both arguments against $\omega$ in each block gives a kernel $K=(1-\omega_y)(1-\omega_t)R$. Thus
\begin{equation}\label{gauss}
 \mathcal I(m;nV_n)=
 e^{n^2(\max_\tau\LL_n+3\sum_a\tau_a^2/4)}
 \prod_a G_{m_a}({\mathcal B})\ \exp\Lambda(K;m),
 \qquad
 \Lambda(K;m)=\log\mathbb E_0 e^{K[\Xi,\Xi]} .
\end{equation}
Here $\max_\tau$ fixes the masses, $G_j({\mathcal B})$ includes division by $j!$, and $\mathbb E_0$ is the normalized Gaussian product on ${\mathcal B}$. The constant follows by evaluation at $\mu^0$ since the semicircle maximizes $\iint\log|x-y|-\int x^2/2$ with value $-3/4$ (integrate its transform $(z-\sqrt{z^2-4})/2$).

\subsection{An analytic comparison}
Let $P$ denote the current field and masses in the local chart, fix $P_*$ and write $K_*=K_{P_*}$. Use centered Chebyshev polynomials
$T_j^0(y)=T_j(y/(2+\eta))-\int T_j(t/(2+\eta))\dd\omega(t)$.
On each block $K_P-K_*$ expands in $T_j^0(y)T_l^0(t)$, $j,l\ge1$, with coefficients bounded by $d(P)\varrho^{-j-l}$, where $\varrho>1$ and $d(P)\to0$ as $P\to P_*$. This follows by Laurent expansion on common Bernstein ellipses followed by centering. For $1<\xi<\varrho$ set
\[
 \mathcal H_{ab}(y,t)={\bf1}_{a=b}\sum_{j\ge1}\xi^{-j}T_j^0(y)T_j^0(t).
\]
This is analytic on smaller neighborhoods. Cauchy--Schwarz, with $\sum_{j\ge1}(\xi/\varrho^2)^j=\xi/(\varrho^2-\xi)$, gives for all real measures, including atomic ones,
\begin{equation}\label{sand}
 |(K_P-K_*)[\chi,\chi]|\le
 \epsilon(P)\mathcal H[\chi,\chi],\qquad
 \epsilon(P)=r d(P)\xi/(\varrho^2-\xi).
\end{equation}

Write $M_0=\sum_a m_a$ and $\pi_a=m_a/M_0$. Appendix~\ref{appbgk} realizes the reference interaction $0$ and the three comparisons $K_*,K_*\pm t_0\mathcal H$ on disjoint translates of the same interval, for a sufficiently small fixed $t_0>0$. The added terms depend only on the counts and cancel from conditional expectations. We compare the partition functions with those terms removed.

\subsection{Uniformity and the constant}
For each fixed $K=K_*,K_*\pm t_0\mathcal H$ compare with zero. By \cite[Corollary 7.2]{BGK} the logarithm of the ratio has the form
\[
 \Lambda(K;m)=M_0^2 D_{2,K}(\pi)+M_0D_{1,K}(\pi)+D_{0,K}(\pi)+o(1)
\]
with smooth coefficients and uniform remainder on a small compact neighborhood of fillings. Label factors cancel and both logarithmic terms cancel since the edge types agree.

Fix rational proportions in that neighborhood and take multiples of a common denominator. Convexity in the coefficient of $K$ bounds the log ratio between the expectations of $K[\Xi,\Xi]$ at the two endpoint laws. Each is $O_\pi(1)$. Indeed one may realign levels at these proportions without changing the conditional law. With $G$ the Cauchy transform of the translated $(\pi_a\omega)_a$, \cite[Lemma 6.3]{BGK} gives $W_1-M_0G=O(1)$ and connected $W_2=O(1)$ on fixed contours. Double Cauchy integration gives the expectation as
\[
 \frac{1}{(2\pi\ii)^2}\oint\!\oint K(z,w)
 \big[W_2(z,w)+(W_1-M_0G)(z)(W_1-M_0G)(w)\big]\dd z\dd w .
\]
Use sums of nested contours around the full translated intervals. The diagonal is included in this expression. Estimating its contribution separately would lose an order. Both growing coefficients vanish on rational proportions, hence everywhere by continuity.

Now $g_m(t)=\Lambda(K_*+t\mathcal H;m)$ is convex and nondecreasing. By \eqref{sand} and the slopes on either side of zero, for $\epsilon(P)<t_0$,
\[
 |\Lambda(K_P;m)-g_m(0)|
 \le \frac{\epsilon(P)}{t_0}(g_m(t_0)-g_m(0)).
\]
The right hand side is uniformly $O(\epsilon(P))$. First hold $P$ fixed and let integral proportions approach $\pi(P)$ to obtain continuity of $D_{0,K_P}(\pi(P))$ at $P_*$. Then apply the inequality to any convergent subsequence of parameters at its limit. This proves the uniform $o(1)$ on compact charts without assuming uniformity of the external expansion over varying interactions.

Finally the Gaussian integral on the line, by the monic Hermite norms and Euler--Maclaurin summation, satisfies
\[
 G_j(\R)=(2\pi)^{j/2} j^{-j^2/2}\prod_{i=1}^{j-1}i!,\qquad
 \log G_j(\R)=-3j^2/4+j\log(2\pi)-\tfrac1{12}\log j+c_G+o(1).
\]
Restriction to ${\mathcal B}$ has exponentially small relative cost. In fact removing a labeled variable at fixed quadratic coefficient $j$ gives the ratio $j^{j-1/2}/(\sqrt{2\pi}\,j!)$. Bounding $|x-y|^2\le(1+x^2)(1+y^2)$ and changing the remaining coefficient to $j-2$ by scaling costs at most $e^{O(j)}$. The tail beyond a sufficiently large fixed $R$ is thus bounded by
$j e^{O(j)}\int_{|x|>R} e^{-jx^2/2}(1+x^2)^{j-1}\dd x$.
On the resulting compact interval the continuous concentration and localization argument of Section~\ref{quad} applies with the Gaussian gap.

In \eqref{replace} the bounded exponent $\sum J/n$ adds $\sum_a\int J_a\dd\mu_a+o(1)$ to the logarithm by concentration. Inserting \eqref{gauss} cancels the Gaussian quadratic terms. The remaining power of $2\pi$ is $-2m_X-m_Y+M_0=-m_X$. The continuous term is
\[
 \mathcal D=r c_G-\tfrac1{12}\sum_a\log\tau_a+
 D_{0,K_P}(\pi(P))+\sum_a\int J_a\dd\mu_a .
\]
This proves Theorem~\ref{sector}.

\section{From fillings to one eigenvalue}\label{select}
The optimal fillings need not be integers. Summing over the nearby integer choices produces a theta factor in each coefficient of the characteristic polynomial. A further step is needed because neighboring coefficients can have different phases. We identify the root with the prescribed index by counting the roots on either side of a spectral gap.

\subsection{Summing over the integer lattice}
Let $d=j-nq$ be bounded and put $\Delta_l=l-nh_n(q)$. Proposition~\ref{capacity} and Taylor's formula give
\begin{align*}
 n^2(F_n(j/n,l/n)-F_n(q))={}&n S_n d+a_n d^2\\
 &+(\Delta_l-p_nd)^T C_n(\Delta_l-p_nd)
 +O((|d|+|\Delta_l|)^3/n).
\end{align*}
The remainder is uniform and tends to zero for $|\Delta_l|\le\log n$. Within a smaller fixed chart, positive curvature gives a bound by a constant times $\exp(-c_6|\Delta_l|^2)$ for the sector weights after removal of the common and linear factors. Outside the chart the truncated upper bound of Section~\ref{quad} and uniqueness at the limit give a strict loss at speed $n^2$. A nearest integer filling is admissible for large $n$ and gives the matching lower exponential scale by Theorem~\ref{sector}. There are only polynomially many sectors. Continuity of $\mathcal D$ therefore gives, with $A_n^0$ independent of $j$,
\begin{equation}\label{sum}
 e_j=A_n^0(2\pi e^{-nS_n})^d e^{-a_nd^2}
 \theta_{C_n}(nh_n(q)+p_nd)(1+o(1)).
\end{equation}
The theta factor is bounded above and away from zero by compactness and the nearest lattice point. No difference of remainders has been differentiated.

For later use, multiply each sector by $\exp(b^Tl)$ for fixed $b\in\R^g$. Let $A_b$ result from scaling the rows or columns of $A$ in independent cell $a$ by $e^{-b_a/2}$, and let $d_a^{\rm grid}$ count its nodes. Each squared minor selects $d_a^{\rm grid}-l_a$ nodes there. Consequently
\[
 e_j(A_b A_b^*)=\exp\{-\textstyle\sum_a b_a d_a^{\rm grid}\}
 \sum_l e^{b^Tl} Z_{j,l}.
\]
The factor outside the sum cancels in coefficient ratios. The tail estimates still hold, after factoring out $e^{nb^Th_n(q)}$, by Gaussian domination locally and the $n^2$ loss elsewhere. Completing the square multiplies the right side of \eqref{sum} outside theta by
\[
 \exp\{nb^Th_n(q)+d b^Tp_n+\tfrac14 b^TC_n^{-1}b\}
\]
and shifts its argument by $C_n^{-1}b/2$.

\subsection{A gap at every index}
Let $Z=\operatorname{diag}(x_i)$, $U=\operatorname{diag}(u)$ on the Clark grid. The difference $ZA-AU$ has rank one, also after any positive row and column scalings. For a best rank $i-1$ approximation $A_{i-1}$, the matrix $ZA_{i-1}-(ZA-AU)$ approximates $AU$ with rank at most $i$ and error at most $\|Z\|\|A-A_{i-1}\|$. Unitarity of $U$ gives
\[
 \lambda_{i+1}\le\rho_{\rm gap}\lambda_i,\quad \rho_{\rm gap}=\max_{x\in X}|x|^2<1
\]
at every index up to the rank. This special displacement estimate also follows from the approach of \cite{BT}. For indices $i_1<\cdots<i_j$ the product relative to the first $j$ terms is at most $\rho_{\rm gap}^{\sum(i_l-l)}$. Summation over partitions yields
\begin{equation}\label{part}
 1\le e_j/(\lambda_1\cdots\lambda_j)\le D_{\rm gap}=\prod_{l\ge1}(1-\rho_{\rm gap}^l)^{-1}.
\end{equation}

\subsection{Selecting the index}
Put $L_n=2\pi e^{-nS_n-2a_n s}$, $u_n=nh_n(q)+p_n s$. On a subsequence where $u_n\to u$ modulo the lattice consider
\[
 P_n(w)=\frac{\det(1-wM/L_n)}{(-w/L_n)^k e_k}
 =\sum_i(-w)^i\frac{e_{k+i}}{e_k L_n^i}.
\]
By \eqref{sum} the coefficient of $(-w)^i$ for fixed $i$ tends to
\[
 e^{-a[(i+1/2)^2-1/4]}
 \frac{\theta_C(u+p(i+1/2))}{\theta_C(u+p/2)}.
\]
On $r_1\le |w|\le r_2$ choose $J$ so large that successive limiting coefficient ratios outwards at $J,-J$ are below $1/(3r_2),r_1/3$ respectively. Newton's inequalities make the corresponding tails geometrically bounded with ratio $1/2$ for large $n$. The initial terms vanish in the successive limits $n\to\infty$, $J\to\infty$. Thus $P_n$ converges locally uniformly off zero to $T_u$ divided by its constant coefficient.

By \eqref{part}, $\lambda_k/L_n$ lies between $D_{\rm gap}^{\pm1}$ times $e_k/(L_ne_{k-1})$, so it stays in a compact subinterval of $(0,\infty)$. Every nonzero limiting root is positive and simple by local zero counting and uniform multiplicative separation. On close circles to either side of a subsequential limit of $L_n/\lambda_k$, the finite index is $-1$ and $0$, respectively, because $P_n$ has a pole of order $k$ and encloses $k-1$ and $k$ zeros. The indices pass to the limit. On annuli the index increases by the number of zeros, so the selected transition is unique. This argument does not count zeros inside a disk containing the singularity of $T_u$ at zero.

Starting from one convergent phase subsequence, use the fixed tilt above with $L_n$ replaced by $L_n e^{b^Tp_n}$. The same argument now realizes the phase $u+C^{-1}b/2$. Thus the transition exists for every phase. Isolating circles and their indices persist under small changes of phase, proving continuity. The subsequence argument and compactness give \eqref{sharp} uniformly for bounded offsets.

\subsection{When does the phase matter?}
Inversion gives $T_{-u}(w)=(-w)^{-1}T_u(1/w)$. It preserves the selected transition, so $f$ is odd and has zero torus integral. If $p\in\Z^g$, the theta coefficient is independent of $i$. The remaining series has, with $v=e^{-2a}$, the Jacobi product
\[
 e^{-a/4}(1-w^{-1})\prod_{j\ge1}(1-v^j)(1-v^jw)(1-v^j/w).
\]
The selected root is $1$, by its indices on $v<|w|<1$ and $1<|w|<v^{-1}$.

Conversely if $f\equiv0$ then $T_u(1)\equiv0$. Poisson summation gives its Fourier coefficient at $m\in\Z^g$ as
\[
 \frac{\pi^{g/2}e^{-\pi^2 m^TC^{-1}m}}{\sqrt{\det C}}
 \sum_{j\in\Z}(-1)^j e^{-a(j+1/2)^2}
 e^{2\pi\ii(m^Tp)(j+1/2)} .
\]
The product above at $w=e^{2\pi\ii m^Tp}$ vanishes precisely when $m^Tp\in\Z$. Taking coordinate vectors proves necessity. This completes Theorem~\ref{main}.

\section{A symmetric example with two phases}\label{example}
Reflection forces an equal split of the circle holes. To turn this observation into an example of Theorem~\ref{main}, we must verify the band geometry and the strict inequalities in (R). We then track the effect of adding one zero at the origin. This changes the parity of the number of circle holes without changing the limiting equilibrium.

Let $n=10l$, $N=6l$, $q=1/2$, and
\begin{equation}\label{sym}
 z(t)=\tanh((\log 2)(t-1/2)/2),\qquad
 B_n(w)=\left(\frac{w^2-1/4}{1-w^2/4}\right)^{N/2}.
\end{equation}
Here $X=[-r_*,r_*]$, $r_*=3-2\sqrt2$, $\gamma$ has density $g_X(x)=c_X/(1-x^2)$, $c_X=2/\log2$, and $\beta=(3/10)(P_{1/2}+P_{-1/2})$.

\begin{proposition}\label{bands}
Condition (R) holds. The hole bands are $[-d,d]$ and the two arcs $|\sin\theta|\le b$, with $0.8r_*<d<0.9r_*$ and $0.49<b<0.53$. The density ratios are below $0.94$ on $X$ and $0.57$ on $Y$.
\end{proposition}
\begin{proof}
We bound each conditional problem using only symmetry and the allowed range of the opposite measure. In this way the band and density estimates apply to the coupled solution without numerical input.

The unique equilibrium is invariant under conjugation and change of sign. Freeze in turn the actual particle measure on the opposite plate. The conditional hole problems minimize $I(\mu)+2\int W\dd\mu$ with
\[
 W_X=U^{\sigma_Y}-U^\gamma,\qquad W_Y=U^{\sigma_X}-U^\beta .
\]
It suffices to exhibit a feasible measure for which $U^\mu+W$ is constant on its support and strictly larger elsewhere. The first variation against any competitor is then nonnegative and the quadratic remainder strictly positive for a nonzero difference.

\paragraph{Interval.}
Write $r_*=R$ locally, $L(x)=\log((R+x)/(R-x))$, $F=W_X'$. Subtraction of $g_X(x)$ in the principal value integral gives
\[
 F(x)=g_X(x)L(x)-x/(1-x^2)+(U^{\sigma_Y})'(x).
\]
Indeed the remaining integral is $-\int(x+y)g_X(y)\dd y/(1-x^2)$. The last derivative vanishes at zero and $|(U^{\sigma_Y})''|\le1/(2(1-R)^2)<3/4$. Since $g_X'L\ge0$, $F'\ge 2c_X/R-6/5-3/4>29$.

Let $\omega_d$ be arcsine probability on $[-d,d]$. The oddness of $F$ leaves just $J(d)=\int xF(x)\dd\omega_d=1/2$ to determine the edge. Substitution $x=d\cos t$ gives strict increase. Integrating
$L(x)=\int_R^\infty((s-x)^{-1}-(s+x)^{-1})\dd s$
against $x\dd\omega_d$ gives $2(R-\sqrt{R^2-d^2})$. Since $g_X<3$ on $|x|\le0.9R$,
\[
 J(0.8R)\le 6R(0.4)+3(0.8R)^2/8<0.45,\qquad
 J(0.9R)\ge2c_XR(1-\sqrt{0.19})-(0.9R)^2>0.51.
\]
The density from Lemma~\ref{local} with scalar field $2W_X$ is
\[
 A_d(x)=\frac{\sqrt{d^2-x^2}}{\pi}H_d(x),\qquad
 H_d(x)=\int\frac{F(x)-F(y)}{x-y}\dd\omega_d(y).
\]
Here $H_d>0$ throughout $(-R,R)$. The exterior level derivative is
$\operatorname{sgn}(x)\sqrt{x^2-d^2}H_d(x)$, giving strict gaps also at the endpoints by continuity.

On $[-d,d]$, $|g_X'|<1.1$, $|L|\le\log19<3$, so $F'\le3L'+4.5$. This inequality passes to divided differences. The density contribution from $L$ alone is
\[
 \frac{\sqrt{d^2-x^2}}{\pi}\int_R^\infty
 \frac{2s\dd s}{(s^2-x^2)\sqrt{s^2-d^2}}
 =\frac2\pi\arctan\frac{\sqrt{d^2-x^2}}{\sqrt{R^2-d^2}}
 \le\frac2\pi\arcsin(0.9).
\]
Thus $A_d\le(6/\pi)\arcsin(0.9)+4.5d/\pi<2.643<0.94g_X$, using $\arcsin(0.9)<1.2$, $d<0.162$ and $c_X>2.85$.

\paragraph{Circle.}
Fold by $t=\sin\theta$, writing $\chi$ for the image of the circle holes. The two preimages carry equal shares by reflection. For $u=e^{\ii\theta}$ and $v=e^{\ii\varphi}$,
$|u-v||u+\bar v|=2|t-\sin\varphi|$.
Hence the hole potential is $\tfrac12 U^\chi(t)-\tfrac12|\chi|\log2$. Double the level equation. Since $|u-x|^2|u+x|^2=(1-x^2)^2+4x^2t^2$, the resulting field $W=2W_Y$ has
\[
 W'(t)=\nu\frac{t}{A^2+t^2}-\int\frac{t}{B_x^2+t^2}\dd\sigma_X(x),
 \qquad A=3/4,\quad B_x=\frac{1-x^2}{2|x|}\ge2\sqrt2
\]
with $B_0=\infty$. For $w_D=D/\sqrt{D^2+b^2}$, $w_\infty=1$, determine $b$ by
$\nu w_A=\int w_{B_x}\dd\sigma_X=:m_b$.
The right side divided by $w_A$ increases strictly from $1/2$ and lies between
\[
 \tfrac12\sqrt{(1+b^2/A^2)/(1+b^2/8)}
 \quad\text{and}\quad \tfrac12\sqrt{1+b^2/A^2}.
\]
At $0.49$ the upper bound is below $3/5$, and at $0.53$ the lower bound exceeds $3/5$.

Set
\[
 H_b^Y(t)=\frac{\nu w_A}{A^2+t^2}
 -\int\frac{w_{B_x}}{B_x^2+t^2}\dd\sigma_X(x),\qquad
 D_b(t)=\frac{\sqrt{b^2-t^2}}{\pi}H_b^Y(t)\quad (|t|<b).
\]
On all of $[-1,1]$,
$H_b^Y(t)\ge m_b((A^2+t^2)^{-1}-(8+t^2)^{-1})\ge m_b(16/25-1/9)>0$.
To verify the mass and levels, use
\[
 G_D(z)=\frac{z-w_D\sqrt{z^2-b^2}}{D^2+z^2},\qquad
 \sqrt{z^2-b^2}\sim z.
\]
The poles at $\pm\ii D$ are removable. The jump gives density
$w_D\sqrt{b^2-t^2}/(\pi(D^2+t^2))$ of mass $1-w_D$ by expansion at infinity. Thus $\nu G_A-\int G_{B_x}\dd\sigma_X$ is the transform of $D_b$ extended by zero, of mass $\nu-q=1/10$. Its boundary average is $W'$. Outside the band the level derivative is $\operatorname{sgn}(t)\sqrt{t^2-b^2}H_b^Y(t)$, proving strict inequality even at $t=\pm1$.

The image of $\beta$ has density
$\nu A\sqrt{1+A^2}/(\pi(A^2+t^2)\sqrt{1-t^2})$
by the Poisson formula. Dropping the subtracted term in $H_b^Y$ bounds the ratio by
\[
 \frac{\sqrt{b^2-t^2}\sqrt{1-t^2}}{\sqrt{A^2+b^2}\sqrt{1+A^2}}
 \le\frac{0.53}{0.75\cdot1.25}<0.57 .
\]
Lift with angular density $|\cos\theta|D_b(\sin\theta)/2$. The Jacobian is nonzero on both closed arcs and $b^2-\sin^2\theta$ has simple zeros at their endpoints. This proves the analytic square-root behavior. The lifted level inequalities hold pointwise on the full circle, proving optimality also against nonsymmetric competitors.
\end{proof}

\begin{proposition}\label{flip}
For \eqref{sym} and $k=n/2$, define
\[
 D_n(B)=\tfrac14\log\frac{\lambda_{k-1}(B)\lambda_{k+1}(B)}
 {\lambda_k(B)^2}.
\]
There is a constant $f_*>0$ such that
\[
 D_n(B_n)=(-1)^{N-k+1}f_*+o(1),\qquad
 D_n(wB_n)=-D_n(B_n)+o(1).
\]
\end{proposition}
\begin{proof}
The second difference removes the part of the log eigenvalue that is affine in the index. It remains to distinguish the two phases and determine the sign at a quarter period.

For either array the symmetry exchanges the arcs at every nearby $Q$. Thus $h_n(Q)=(\nu_n-Q)/2$, $p=-1/2$, and for any central index $j$ the phase is $(N_n-j)/2+1/4$ modulo one. Write $C=(c)$. Separating even indices and pairing $i$ with $-1-i$ gives
\[
 T_u(1)=\sum_{i\ {\rm even}}e^{-a(i+1/2)^2}
 \big[\theta_c(u-1/4)-\theta_c(u+1/4)\big].
\]
This is positive for $0<u\le1/4$. After Poisson summation the Jacobi product for $\theta_c$ has variable factors $1+2v\cos(2\pi u)+v^2$ with $0<v<1$, giving strict decrease on $[0,1/2]$. At $u=0$ the theta coefficients are constant in $i$, so the selected root is $1$ and $T'_0(1)>0$ by the product in Section~\ref{select}. It moves to the left for small positive $u$ and cannot return through $1$. Hence $f_*=f(1/4)>0$ and $f(-1/4)=-f_*$. Taking the indicated second difference in \eqref{sharp} cancels the affine part. Multiplication by $w$ increases the degree by one and preserves the limiting data, proving the sign reversal.
\end{proof}

In fact $\widetilde M=M+vv^*$ with $v_i=\sqrt{d_i}B_n(x_i)$, while the Poisson measure changes by $d\theta/(2\pi n)$. Thus replacing current fillings by data depending only on the weak limit can miss even the sign of a second difference.

\section{Numerical checks}
We first check the absolute scale of a single eigenvalue. We then use neighboring levels to isolate the oscillation and the curvature separately. Finally we vary the zeros to test how the current equilibrium enters the prediction.

\paragraph{Absolute scale.}
Figure~\ref{figbranches} uses the unmodified product in \eqref{sym}. The equilibrium computation described below gives $S\simeq2.53934073$, $a\simeq2.92442559$ and $c\simeq3.93788266$. With $p=-1/2$ the selected root gives $f_*\simeq0.33330273$. We used 128 collocation nodes per band and compared with 32 and 64. The plotted points use the unrounded $S,a$ and eigenvalues computed separately in the two parity blocks.

\paragraph{Alternating statistic.}

The following calculations illustrate Proposition~\ref{flip}. The table uses the Malmquist basis with alternating zeros $1/2,-1/2$ and appends zero last. The second computation splits the original matrix into even and odd blocks. With $x_i,x_j>0$ the even block has entries
$2\sqrt{d_i d_j}(1-B_n(x_i)B_n(x_j))/(1-x_i^2x_j^2)$,
and the odd block multiplies these by $x_ix_j$. Both computations agree on the shared sizes to the digits shown.
\begin{center}
\begin{tabular}{rrr@{\qquad}rr}
\toprule
$n$ & $D_n(B_n)$ & $D_n(wB_n)$ & $n$ & $(-1)^{N-k+1}D_n(B_n)$\\
\midrule
20&$-0.333116$&$0.073369$&130&0.305532\\
30&$0.212091$&$-0.231237$&140&0.335148\\
80&$-0.335874$&$0.250347$&150&0.309232\\
90&$0.293116$&$-0.299868$&160&0.334967\\
100&$-0.335618$&$0.266637$&170&0.312059\\
110&$0.300473$&$-0.306028$&180&0.334816\\
\bottomrule
\end{tabular}
\end{center}
The two parities approach the predicted common signed limit at visibly different speeds. No rate follows from Theorem~\ref{main}. Solving the two conditional equations numerically gives $d\simeq0.149253$, $b\simeq0.509205$. These numbers are not used in Proposition~\ref{bands}. The ancillary scripts \texttt{update.py}, \texttt{spectrum.py}, \texttt{bands.py} reproduce the spectral and endpoint checks. The script \texttt{identity.py} tests the finite complement identity with complex and repeated zeros.

\paragraph{Checks independent of the phase.}
A second statistic,
$\frac14\log(\lambda_{k-1}/\lambda_{k+1})$, tends to $a$ since the two neighboring phases agree modulo one. The block computation gives $2.920438$ at $n=100$ and $2.922415$ at $n=180$. The finite identity check enumerates all pairs of equal-size subsets for $(n,N)=(4,5),(5,5),(6,4)$. Over the 588 pairs the maximum relative discrepancy in \eqref{comp} was below $10^{-88}$ at 90 decimal digits. This also checks the exponent of $c_0$ on both sides of $N=n$. For the update test, repeating $n=80$ with 80 extra decimal digits left all reported digits unchanged.

\subsection*{Varying complex zeros}
Use the grid of \eqref{sym}, $N=3n/5$, $k=n/2$ and conjugate pairs sampled from disks. For each tested index $j$ put $q_j=(j-1/2)/n$ and compare
\[
 R_j=\log\lambda_j+nF_n'(q_j)-\log(2\pi),\qquad
 P_j=f_{n,j}(nh_n(q_j)).
\]
Here $f_{n,j}$ uses the current curvatures and slope at $q_j$. This form follows asymptotically from \eqref{sharp} by Taylor expansion for bounded offsets, continuity of the selected simple root and convergence of the parameters. We use the observed band configurations in the numerical solver. These experiments do not certify (R).

\paragraph{First sample.}
We use uniform disk draws in $|z-0.55|\le0.25$ for $g=0$. For $g=1$ the proportions are approximately $35\%$ in that disk and $65\%$ in $|z+0.45|\le0.2$. The equilibrium calculation used 1024 interval points and 4096 circle points. The two columns of $R_k$ use two arrays per size. For two arcs, the comparison uses three arrays per size and $j=k-1,k,k+1$. We compute the root mean square of $R_j-P_j$ from the originally reported rounded pairs. In this sample the solver evaluates the energy slope and the optimal filling at each $q_j$, using the central curvatures and filling slope for all three indices.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
&\multicolumn{2}{c}{$g=0$}&\multicolumn{2}{c}{$g=1$}\\
$n$&$R_k$ (1)&$R_k$ (2)&sign matches&RMS\\
\midrule
40&$-0.01295$&$-0.01327$&9/9&0.0756\\
60&$-0.00973$&$-0.00889$&9/9&0.0643\\
80&$-0.00643$&$-0.00614$&9/9&0.0433\\
\bottomrule
\end{tabular}
\end{center}
The one-arc residuals have magnitude close to $0.5/n$ on this sample. Repeating the two-arc calculation with four-decimal pairs gives RMS values $0.0757$, $0.0643$ and $0.0433$, again with all 27 signs correct. The archived rounded observations and \texttt{random-summary.py} reproduce these summaries. The code in \texttt{anc/claude} regenerates the arrays and computes the spectra and equilibria using seeds 1 and 2 for one arc and 1, 2 and 3 for two arcs.

\paragraph{Second sample.}
The script \texttt{arrays.py} generates fresh arrays with a recorded seed rule for each size and band count. It diagonalizes \eqref{matrix} at $2n+50$ decimal digits. Independently, it solves the signed equilibrium equations in double precision by Chebyshev collocation. Each arc is centered at $1$ or $-1$ by conjugation symmetry in the assumed topology. We solve for both interval endpoints and the arc widths by requiring the density relative to arcsine measure to vanish at the endpoints. In scaled coordinates $x=\cos t$, $y=\cos v$ the singular kernel is integrated using
\[
 -\log|x-y|=\log2+2\sum_{j\ge1}\cos(jt)\cos(jv)/j
\]
away from the diagonal, with the truncated expansion used for product integration. The levels give $F_n'$ and the same linear systems with prescribed charges give the curvatures by Proposition~\ref{capacity}. We check the dominant Laurent terms on $|w|=e^{\pm1.2}$ for the truncated series to bracket the selected root.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
 & $g=0$ &\multicolumn{3}{c}{$g=1$, observed $R_j$ / predicted $P_j$}\\
$n$&$R_k$&$k-1$&$k$&$k+1$\\
\midrule
40&$-0.01304$&$0.131/0.226$&$-0.253/{-0.192}$&$0.038/0.044$\\
60&$-0.00828$&$-0.025/0.019$&$0.056/0.107$&$-0.304/{-0.298}$\\
80&$-0.00686$&$0.077/0.119$&$-0.322/{-0.320}$&$0.407/0.428$\\
\bottomrule
\end{tabular}
\end{center}
Increasing the order from 32 to 64 per band changed the computed parameter vectors by less than $10^{-8}$ in maximum norm. This is a mesh comparison, not a bound on the error. At $n=60$, $j=29$, the residual and prediction have opposite signs. The asymptotic error in \eqref{sharp} need not be small compared with a correction near zero. Neither sample establishes a convergence rate.
\paragraph{Scope of the result.}
The proof uses a fixed compact subdisk and a regular limiting equilibrium. It supplies no uniform rate as a gap closes, a band reaches its upper constraint or zeros approach the circle. The alternating statistic removes the entire affine term in the logarithm. Figure~\ref{figbranches} retains the absolute normalization.

\appendix
\section{Fixed models for the continuous comparison}\label{appbgk}
Section~\ref{bgk} uses the fixed-filling expansion of \cite{BGK} at a finite set of interactions. Here we put the separate semicircle ensembles on a common real line and cancel the unwanted cross interactions. The freedom to add functions of the counts lets us stabilize the energy also for variations that change the fillings. At fixed counts these additions leave the probability law unchanged.

Use the notation of \cite{BGK} at inverse temperature two and interaction order two. Translate the copies of ${\mathcal B}$ to disjoint intervals $x=c_a+y$ on the real axis. Write $M_0=\sum m_a$ and $\pi_a=m_a/M_0$. For $K=0$ or $K=K_*+t\mathcal H$, $|t|\le t_0$ small, take the interaction in the ordered sum $\frac12\sum_{i,j}\mathcal T(x_i,x_j)$ to be
\begin{align*}
 \mathcal T_{ab}(x,x')={}&-2{\bf1}_{a\ne b}\log|x-x'|
 -{\bf1}_{a=b}(y^2+y'^2)/2+2K_{ab}(y,y')\\
 &-2L{\bf1}_{a=b}+d_a^*+d_b^* .
\end{align*}
The first term cancels every cross Vandermonde pair. Centering gives $K[\mathcal N,\mathcal N]=K[\Xi,\Xi]$. The last terms add
$-L\sum m_a^2+M_0\sum d_a^*m_a$, common to the numerator and denominator. Their role is to control changes of the component masses in the hypotheses of the external theorem.

\paragraph{Convexity (Hypothesis 3.2).}
For a variation $\eta'$ of zero mass on every interval, half the quadratic form of \cite[Eq.~(3.1)]{BGK} at $K_*$ equals
\[
 E=I\big(\textstyle\sum_a\eps_a (u_a)_\#\eta'_a\big)
\]
using the transports at $P_*$. This follows by cancellation of the local logarithms in $R$ and by zero masses. At $K=0$ use instead the sum of the individual neutral logarithmic energies. In either case
$|\eta'_a(F)|\le C_1\|F\|_{C^1({\mathcal B})}\sqrt E$.
To see this, extend the test along one arc in a disjoint tube with a smooth cutoff, extending across the endpoints first. Its Dirichlet norm is bounded by a constant times the stated norm. Apply the Dirichlet identity and Cauchy--Schwarz. Since $|T_j'|\le j^2$ on $[-1,1]$, we obtain $\mathcal H[\eta',\eta']\le C_2 E$. Choose $t_0C_2<1/2$.

For any total-mass-zero variation write $\chi_a=\eta'_a+b_a\omega_{\mathcal B}^{\rm arc}$ with the arcsine probability on all of ${\mathcal B}$. Its logarithmic potential is constant there, so the singular cross terms with $\eta'_a$ vanish. The smooth cross terms are bounded by the test estimate. Thus
\[
 \tfrac12\mathcal Q[\chi]\ge E/2-C_3|b|\sqrt E+(L-C_4)|b|^2
 \ge E/4+(L-C_4-C_3^2)|b|^2 .
\]
Take $L$ large. This proves strict positivity on the full required space.

For clarity, in the Fourier energy convention of \cite[Eq.~(3.2)]{BGK}, restriction to each separated interval by smooth cutoff preserves the inhomogeneous $H^{-1/2}$ norm up to a constant by weighted convolution. After subtraction of the arcsine mass the Fourier transform is $O(|t|)$ at zero by compact support. Convolution on slightly enlarged intervals converges in neutral log energy by dominated convergence in the Fourier integral. The remaining kernels are smooth differences of logarithms and converge under weak convergence with bounded total variations. This passes the tube estimate to finite-energy measures for each test before summing the Chebyshev bounds.

\paragraph{Equilibrium and analyticity.}
The candidate $(\pi_a\omega)_a$ annihilates every centered block for all fillings. At fixed fillings its levels have the Gaussian strict drop off the bands, with derivative $-\pi_a\operatorname{sgn}(y)\sqrt{y^2-4}$ outside $[-2,2]$. Its value including the stabilizer is
$-(3/4+L)\sum\pi_a^2+\sum d_a^*\pi_a$.
Choosing $d_a^*=(3/2+2L)\pi_a^*$ equalizes levels at the base proportions. Strict convexity proves uniqueness. This verifies the compact confinement and equilibrium requirements of Hypotheses 2.1 and 3.1, with one soft band per interval and no exterior equality, as required for off-criticality. For Hypothesis 5.1 take the branch of the cross logarithm with the real difference given its fixed sign on each rectangle. On diagonal blocks the cross logarithm is absent. All other terms extend analytically. These checks apply to the fixed models and nearby fillings.

\section*{Status and use of generative AI}
ChatGPT assisted with the arguments, manuscript preparation and numerical computations. Claude contributed checks of intermediate drafts, the capacitance interpretation and independent numerical comparisons. This manuscript presents a working proof. It has not been peer reviewed or formally verified.

\end{document}